\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\usepackage[margin=1in,headheight=15pt]{geometry}
\definecolor{blueink}{HTML}{154C61}
\usepackage[colorlinks=true,allcolors=blueink]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}\newcommand{\OO}{\mathcal O}
\newcommand{\Mov}{\overline{\mathrm{Mov}}}\newcommand{\Eff}{\overline{\mathrm{Eff}}}\newcommand{\Nef}{\mathrm{Nef}}\newcommand{\Bg}{\mathrm{Big}}
\newcommand{\U}{\mathcal U}\newcommand{\cC}{\mathcal C}\newcommand{\M}{\mathfrak M}
\DeclareMathOperator{\vol}{vol}\DeclareMathOperator{\intr}{int}
\title{\color{blueink}\bfseries BPS black holes and movable curves\\ on Calabi--Yau threefolds}
\author{Christopher D. Long}
\date{27 December 2026}
\hypersetup{pdftitle={BPS black holes and movable curves on Calabi-Yau threefolds},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Alim, Heidenreich and Rudelius argued that the charges of BPS black holes in M-theory on a Calabi--Yau threefold fill the dual of the cone of effective divisors. Gendler et al.\ asked for a mathematical proof. The geometric core is a theorem of Lehmann and Xiao on movable curve classes. We give a short proof for threefolds and show that $D\mapsto D^2$ is a $C^1$ diffeomorphism of the interiors, including across flop walls. For any vacuum and the chosen BPS orientation, the static spherical two-derivative flow reaches a regular horizon of positive area with the scalar in the interior of the extended K\"ahler cone throughout, including at the horizon, exactly for charges in the interior of the dual cone. These flows cross only finitely many flop walls. We classify the first exit for exterior charges, including a collapse of the warp factor at constant scalar, and deduce concavity of the entropy to the power $2/3$.
\end{abstract}

\section{The question and the answer}

Let $X$ be a smooth projective Calabi--Yau threefold with $h^1(\OO_X)=0$, so that $N^1(X)_\R=H^2(X,\R)$. M-theory on $X$ gives five-dimensional supergravity with $h^{1,1}(X)-1$ vector multiplets. Their scalars are K\"ahler classes of fixed volume in the extended K\"ahler cone, formed by the K\"ahler cones of all threefolds $X_i$ obtained from $X$ by flops, together with the walls between them \cite{witten}. Electric charges $q\in H_2(X,\Z)$ are carried by M2-branes on curves.

We use the closed cones $\Nef(X_i)\subset\Mov\subset\Eff$ of nef, movable and pseudoeffective divisor classes in $N^1(X)_\R$. The open cone $\Bg$ is the interior of $\Eff$, and we put
\[
 \U=\intr\Mov ,\qquad \cC=\{q\in N_1(X)_\R:\ q\cdot E\ge0\ \text{for all }E\in\Eff\}.
\]
By \cite{bdpp}, $\cC$ is the closed cone generated by movable curves. Let $\vol(D)$ be the volume of a divisor class. If $D\in\Nef(X_i)$ then $\vol(D)=D^3$, computed on $X_i$. For $D\in\Mov\cap\Bg$ define $\Phi(D)=D^2\in N_1(X)_\R$, computed on any $X_i$ on which $D$ is nef. This is well defined by \eqref{bfj} below. In physical terms the components of $\Phi(D)$ are the dual coordinates, proportional to the volumes of divisors.

Alim, Heidenreich and Rudelius \cite{ahr} gave physical arguments that $\overline{\Phi(\U)}=\cC$, and deduced that every charge in the interior supports BPS black holes. They checked examples. Gendler et al.\ \cite[footnote 7]{ghmmr} note that a mathematical proof would be interesting. Vafa, Wu and Xu \cite{vwx} state the identification of the two cones, observing that a regular attractor point gives a movable class. They do not address whether every class arises. The missing step is known in birational geometry.

\begin{theorem}[Lehmann--Xiao {\cite[Theorem 1.8 and Corollary 3.20]{lx}}, for threefolds]\label{main}
The map $\Phi:\U\to\intr\cC$ is a homeomorphism.
\end{theorem}

We give a short proof in Section~\ref{proof} and add the following.

\begin{proposition}\label{smooth}
$\Phi:\U\to\intr\cC$ is a $C^1$ diffeomorphism. For every $D\in\U$ the quadratic form $a\mapsto D\cdot a^2$ on $N^1(X)_\R$ is well defined and has signature $(1,h^{1,1}-1)$, including on flop walls.
\end{proposition}

For $q\in\cC$ let
\begin{equation}\label{M}
 \M(q)=\inf_{D\in\Bg}\left(\frac{q\cdot D}{\vol(D)^{1/3}}\right)^{3/2} .
\end{equation}
If $q=\Phi(D)$ with $D\in\U$, then $\M(q)=\vol(D)$. Let $\R^4$ be the space transverse to the time direction. In a vacuum with K\"ahler class $D_\infty\in\U$, $\vol(D_\infty)=1$, put $h=\Phi(D_\infty)$. We work in the two-derivative theory and fix the BPS orientation in which the charge enters the harmonic functions with a plus sign. The static equations \cite{sabra,chou} give
\begin{equation}\label{H}
 H(x)=h+\sum_a\frac{q_a}{|x-x_a|^2},\qquad \Phi(D(x))=H(x),
\end{equation}
\begin{equation}\label{metric}
 ds^2=-\M(H)^{-4/3}dt^2+\M(H)^{2/3}dx^2,\qquad A\propto \frac{D(x)}{\M(H)}\,dt,\qquad Y(x)=\frac{D(x)}{\vol(D(x))^{1/3}},
\end{equation}
where $Y$ is the physical K\"ahler class of unit volume. The auxiliary class $D$ also carries the scale of the metric. We follow this branch while $D\in\U$, including the internal flop walls, without adjoining Weyl images. Charges are viewed in the real numerical space throughout.

\begin{theorem}\label{bh}
Let $q\neq0$ and let $D_\infty\in\U$ be any unit-volume vacuum. For one centre set $r=|x|$.
\begin{enumerate}
\item[(a)] If $q\in\intr\cC$, the single-centre flow stays in $\U$ up to the horizon, with finitely many changes of chamber. The metric has a nondegenerate $C^2$ extension at $r=0$. The limiting area and scalar are
\[
 2\pi^2\M(q)>0,\qquad \frac{\Phi^{-1}(q)}{\M(q)^{1/3}}.
\]
For finitely many distinct centres with all $q_a\in\intr\cC$, the exterior scalars stay in $\U$ and the same area and scalar limits hold at each centre with $q$ replaced by $q_a$.
\item[(b)] If $q\notin\cC$, then $H$ first leaves $\intr\cC$ at a radius $r_0>0$ as $r$ decreases from infinity. There is a prime divisor $E$ with $q\cdot E<0$, and for every such $E$,
\[
 r_0^2=\max_{0\ne B\in\Eff}\frac{-q\cdot B}{h\cdot B}=\sup_{F\ {\rm prime}}\frac{-q\cdot F}{h\cdot F}\ge\frac{-q\cdot E}{h\cdot E}.
\]
There is no regular static Killing horizon at or outside $r_0$. Write $H_0=H(r_0)$.
\begin{itemize}
\item If $H_0=0$, equivalently $q=-r_0^2h$, the spatial warp factor collapses with $Y\equiv D_\infty$.
\item If $\M(H_0)>0$, then $Y$ tends to a finite wall where a divisor shrinks.
\item If $H_0\ne0$ and $\M(H_0)=0$, then $\|Y\|\to\infty$ in any fixed norm on the divisor space.
\end{itemize}
\item[(c)] If $q\in\partial\cC$, then $Y\in\U$ for $r>0$ and the limiting area as $r\to0$ is $2\pi^2\M(q)$. If $\M(q)>0$, then $Y$ tends to a wall where a divisor shrinks. If $\M(q)=0$, then $\|Y\|\to\infty$.
\end{enumerate}
\end{theorem}

Thus for every vacuum the nonzero charges whose single-centre flow \eqref{H} reaches a regular horizon of positive area with $Y(r)\in\U$ for all $r>0$ and $Y(0)\in\U$ are exactly those in $\intr\cC$. This criterion concerns the fixed orientation of \eqref{H}. Reversing the supersymmetry projection reverses the charge sign in that equation.

\begin{corollary}\label{ent}
For $q\in\intr\cC$ the entropy is $S(q)=\pi^2\M(q)/(2G_5)$. For non-proportional $q_1,q_2\in\intr\cC$,
\[
 S(q_1+q_2)^{2/3}>S(q_1)^{2/3}+S(q_2)^{2/3} .
\]
In particular one centre has more entropy than two with the same total charge.
\end{corollary}

\section{Proof of the geometric statements}\label{proof}

\paragraph{Input.} The divisor volume $\vol$ is continuous on $N^1(X)_\R$, positive exactly on $\Bg$, and $C^1$ on $\Bg$, with
\begin{equation}\label{bfj}
 \tfrac{d}{dt}\Big|_{t=0}\!\vol(D+tB)=3\,\langle D^2\rangle\cdot B ,
\end{equation}
where $\langle D^2\rangle=D^2$ if $D$ is nef, and $\vol^{1/3}$ is concave. If $A,B$ are nef and big and $\vol(A+B)^{1/3}=\vol(A)^{1/3}+\vol(B)^{1/3}$, then $A$ and $B$ are proportional \cite{bfj}. Volumes do not change under flops. By Kawamata \cite[Theorems 1.9, 2.3, 2.6 and Corollary 2.7]{kaw}, $\Mov\cap\Bg$ is the union of the cones $\Nef(X_i)\cap\Bg$. This union is locally finite in $\Bg$ and each cone is locally rational polyhedral there. Every face of $\Nef(X_i)$ that meets $\Bg$ belongs to a birational contraction, and the faces of $\Mov$ that meet $\Bg$ belong to contractions of divisors. The $X_i$ are smooth \cite{kollar}. Every $D\in\Bg$ has a divisorial Zariski decomposition $D=P+N$ with $P\in\Mov\cap\Bg$, $N$ effective and $\vol(P)=\vol(D)$ \cite{bouck}.

\begin{lemma}\label{strict}
Let $f=\vol^{1/3}$ and $D,B\in\U$. Then $\Phi(D)\cdot B\ge f(D)^2f(B)$, with equality only if $B$ is proportional to $D$.
\end{lemma}
\begin{proof}
By \eqref{bfj} $df_D(B)=\Phi(D)\cdot B/f(D)^2$. Since $f$ is concave and homogeneous of degree one, $f(B)\le df_D(B)$. If equality holds, then $f$ is affine on the segment $[D,B]\subset\U$. The segment is compact in $\Bg$, so it meets finitely many cones $\Nef(X_i)$, and one of them contains a subsegment of positive length. The equality case of \cite{bfj} shows that its endpoints are proportional. Then $D$ and $B$ are proportional.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
\emph{Image.} Let $D\in\U$ and $0\ne e\in\Eff$. The volume does not decrease in the direction $e$, so $\Phi(D)\cdot e\ge0$. Suppose it vanishes. The function $s\mapsto f(D+se)$ is concave and nondecreasing with derivative zero at $s=0$, so it is constant for small $s\ge0$. Then it is affine on a segment in $\U$, and as in Lemma~\ref{strict} $e$ is proportional to $D$. But $\Phi(D)\cdot D=\vol(D)>0$, a contradiction. So $\Phi(D)$ is positive on $\Eff\setminus0$, that is, $\Phi(D)\in\intr\cC$.

\emph{Injectivity.} If $\Phi(D)=q$, then by Lemma~\ref{strict} $D$ is, up to scale, the only minimum of $q\cdot B/f(B)$ on $\U$. The scale is fixed because $\Phi$ is homogeneous of degree two.

\emph{Surjectivity.} Let $q\in\intr\cC$. On the compact intersection of $\Eff$ with the unit sphere, $q$ has a positive minimum $c_q$. Hence $q\cdot D\ge c_q\|D\|$ on $\Eff$. The set $\{D\in\Mov:\vol(D)\ge1\}$ is closed and contains a large ample class. Its sublevel sets for $q\cdot D$ are compact, so the minimum $m>0$ is attained at some $D_*$. Scaling gives $\vol(D_*)=1$. For any $D\in\Bg$ with positive part $P$, rescale $P$ to unit volume to get
\[
 q\cdot D\ \ge\ q\cdot P\ \ge\ m\,f(P)\ =\ m\,f(D),
\]
with equality at $D_*$. So $D_*$ minimizes $q\cdot D-m f(D)$ on the open cone $\Bg$ even if it is on the movable boundary. Differentiating in every direction by \eqref{bfj} gives $q=m\,\Phi(D_*)$. If $D_*\in\partial\Mov$, then by \cite[Corollary 2.7]{kaw} on some $X_i$ it lies on a face corresponding to the contraction of a prime divisor $E$. It is the pullback of a class under this contraction, which maps $E$ to a curve or a point. Hence $D_*^2\cdot E=0$ by the projection formula. The strict transform of $E$ on $X$ is a prime divisor, so $q\cdot E=0$ contradicts $q\in\intr\cC$. Thus $D_*\in\U$ and $q=\Phi(\sqrt m\,D_*)$.

\emph{Continuity.} $\Phi$ is continuous by \eqref{bfj}, and a continuous bijection between open subsets of $\R^n$ is a homeomorphism by invariance of domain.
\end{proof}

In fact $\M(\Phi(D))=\vol(D)$ for every $D\in\Mov\cap\Bg$, including the big boundary of $\Mov$. Indeed, $\Phi(D)\in\cC$ by continuity from $\U$. The supporting inequality $f(B)\le df_D(B)$ holds for all $B\in\Bg$, with equality at $B=D$. Thus $\inf_{B\in\Bg}\Phi(D)\cdot B/f(B)=f(D)^2$.

\begin{proof}[Proof of Proposition~\ref{smooth}]
Let $D\in\U$ be nef on $X_i$. Write $\varphi:X_i\to Y$ for the contraction of the minimal nef face containing $D$, so $D=\varphi^*H$ with $H$ an ample $\R$-divisor class. If $\varphi$ contracted a prime divisor $E$, then $\Phi(D)\cdot E=0$, against Theorem~\ref{main}. Its exceptional locus therefore has dimension at most one, and the positive-dimensional fibres lie over finitely many points.

\emph{The form is well defined.} If $D$ is nef on $X_k$ as well, choose a rational class near $D$ in the relative interiors of both minimal faces. This is possible by imposing the rational wall equalities at $D$ on both models and keeping the remaining inequalities strict. A sufficiently divisible integral multiple defines the same contractions as $D$. Its section ring is unchanged by strict transform, since the models agree in codimension one and are normal. The contractions therefore have a common target $Y$, the Proj of this ring. Both models agree over the complement of finitely many points of $Y$.

Write $H=\sum c_jH_j$ with $c_j>0$ and $H_j$ ample and integral. For large $m$ a general member of $|mH_j|$ avoids all these points and is smooth by Bertini on the common open set. Its inverse image $S_j$ is the same surface on both models. It follows that
\[
 m\,D\cdot a\cdot b=\sum_j c_j(a|_{S_j}\cdot b|_{S_j})
\]
is independent of the model. Near $D$ only finitely many chambers occur and all contain $D$. On each, $\Phi(D+v)=\Phi(D)+2D\cdot v+O(\|v\|^2)$ with the same linear term. The derivative $v\mapsto2D\cdot v$ varies continuously since the finitely many linear formulas for it agree on their overlaps.

\emph{It is nondegenerate.} Suppose $D\cdot a=0$ in $N_1$. Then $D|_{S_j}\cdot a|_{S_j}=0$ for all $j$, and $D|_{S_j}$ is ample. By the Hodge index theorem $a|_{S_j}^2\le0$, with equality only if $a|_{S_j}=0$ in $H^2(S_j,\R)$. Since $\sum c_ja|_{S_j}^2=m\,D\cdot a^2=0$, we get $a|_{S_1}=0$.

This is the small-contraction case of the semismall Lefschetz principle \cite{dcm}. To see directly that restriction to $S_1$ is injective, put $V=X_i\setminus S_1$ and $W=Y\setminus\varphi(S_1)$. The restricted map $V\to W$ is proper with connected fibres. By proper base change $\varphi_*\R=\R$, the sheaves $R^j\varphi_*\R$ for $j=1,2$ are supported at finitely many points and the higher ones vanish. Thus the only possible term of total degree four on the Leray $E_2$ page is $H^4(W,\R)$. It vanishes by the affine cohomology bound since $W$ is an affine complex threefold, possibly singular. Therefore $H^4(V,\R)=0$. Poincar\'e duality on the smooth real six-manifold $V$ gives $H^2_c(V,\R)=0$. The exact sequence
\[
 H^2_c(V,\R)\longrightarrow H^2(X_i,\R)\longrightarrow H^2(S_1,\R)
\]
now gives $a=0$.

At an ample class the signature is $(1,h^{1,1}-1)$ by the Hodge index theorem. $\U$ is connected and the form is nondegenerate and continuous on it, so the signature is constant. The inverse function theorem finishes the proof.
\end{proof}

The moduli metric at $D$ is proportional to $-D\cdot a^2$ on $\{a:D^2\cdot a=0\}$. By the proposition it stays positive on flop walls. Differentiating $\M(q)=q\cdot D$ with $q=\Phi(D)$ and using $D\cdot dq=2q\cdot dD$ gives $d\M=\tfrac32D\cdot dq$. Thus $\M$ is $C^2$ on $\intr\cC$, and the spacetime metric \eqref{metric} is $C^2$ across flops.

\section{Proof of the statements on black holes}

\begin{proof}[Proof of Theorem~\ref{bh}]
(a) The convex cone $\intr\cC$ contains $h$ and the $q_a$, hence $H(x)$ away from the centres. Up to scale, these harmonic values belong to the compact convex hull of $h$ and the $q_a$ in $\intr\cC$. Its image under $\Phi^{-1}$ is compact in $\U$ and meets only finitely many nef chambers.

For a single centre the normalized harmonic values trace the segment $[h,q]$. Cover its compact inverse image by finitely many small closed polyhedral neighbourhoods inside $\U$ on which the chambers are polyhedral. Each chamber piece has a semialgebraic image by the Tarski--Seidenberg theorem, since $\Phi$ is quadratic there. The same applies to the wall pieces. Their parameter sets on the segment are finite unions of points and intervals. Thus only finitely many chamber changes occur, allowing also for intervals contained in a wall.

With $r=|x-x_a|$ we have $r^2H\to q_a$. Homogeneity gives $rD\to\Phi^{-1}(q_a)$ and $r^2\M(H)^{2/3}\to\M(q_a)^{2/3}$. This gives the scalar limit and the limiting round three-sphere of area $2\pi^2\M(q_a)$. Smooth extension for several centres is a separate question. Even in five-dimensional Einstein--Maxwell theory multicentre horizons can have limited differentiability \cite{cr}.

For a single centre let $s=r^2$ and $F(s)=\M(q+sh)^{2/3}$. The function $F$ is positive and $C^2$ on an open interval about zero. The time and radial terms in \eqref{metric} are $-s^2 F^{-2}dt^2+F\,ds^2/(4s^2)$. In the ingoing coordinate $dv=dt+F^{3/2}ds/(2s^2)$ the spacetime metric becomes
\[
 -s^2F^{-2}dv^2+F^{-1/2}dv\,ds+F\,d\Omega_3^2 .
\]
Its $(v,s)$ block has determinant $-1/(4F)$. This gives a nondegenerate $C^2$ extension through the null surface $s=0$, with $Y=\Phi^{-1}(q+sh)/\sqrt F$ of class $C^1$ there. In this chart the potential in \eqref{metric} is proportional to
\[
 sF^{-3/2}L(s)\,dv-\frac{L(s)}{2s}\,ds,\qquad L(s)=\Phi^{-1}(q+sh).
\]
The radial term is exact on the exterior, so the remaining term gives a $C^1$ gauge potential across the horizon.

\emph{Boundary limits for (b) and (c).} Put $P=\M^{2/3}$. This is a nonnegative homogeneous concave function of degree one and is upper semicontinuous as the infimum of linear functions in \eqref{M}. For $z\in\partial\cC$ and $t\downarrow0$,
\[
 P(z+th)\longrightarrow P(z),\qquad
 P((1-t)z+th)\longrightarrow P(z).
\]
Indeed, concavity and homogeneity give the lower bounds $P(z)+tP(h)$ and $(1-t)P(z)+tP(h)$, respectively. Write $w$ for either approaching class. The physical scalar depends only on the ray of $w$ and is
\[
 Y(w)=\frac{\Phi^{-1}(w)}{\sqrt{P(w)}},\qquad
 \Phi(Y(w))=\frac{w}{P(w)}.
\]
If $\M(z)>0$, then $z=\Phi(L)$ for a unique $L\in\Mov\cap\Bg$, with $\Phi^{-1}(w)\to L$ by \cite[Theorems 3.12 and 3.15]{lx}. Hence $Y(w)\to L/\sqrt{P(z)}$. By Theorem~\ref{main} $L\notin\U$, so it lies on a divisorial wall by \cite[Corollary 2.7]{kaw}. If $z\ne0$ and $\M(z)=0$, the norm of $w/P(w)$ tends to infinity. Any bounded subsequence of the scalars would have a convergent subsequence with limit in $\Mov$ of volume one by continuity of divisor volume. The limit would be big, where $\Phi$ on $\Mov$ is continuous by \eqref{bfj}. This contradicts the divergence of $\Phi(Y(w))$.

(b) Write $u=1/r^2$. The cone $\Eff$ is the closed cone generated by prime divisors, so some $E$ has $q\cdot E<0$. The set of $u\ge0$ with $h+uq\in\intr\cC$ is an interval $[0,u_0)$ by openness and convexity. For every such divisor $E$, the pairing vanishes at $u=h\cdot E/(-q\cdot E)$, giving $0<u_0\le h\cdot E/(-q\cdot E)$. In fact the slice $\{B\in\Eff:h\cdot B=1\}$ is compact by strict interiority of $h$. The maximum $R$ of $-q\cdot B$ on it is positive, and $h+uq$ is interior precisely when $1-uR>0$ for $u\ge0$. The slice is the closed convex hull of normalized prime classes. Hence the maximum equals the supremum over primes, which need not be assumed attained. Thus $r_0^2=1/u_0=R$. The first exit value $H_0=h+u_0q$ lies on $\partial\cC$. As $u\uparrow u_0$, $H=(1-t)H_0+th$ with $t=1-u/u_0$, so the preceding limits apply for $H_0\ne0$.

If $H_0=0$, then $q=-ch$ for $c=1/u_0>0$. For $r>\sqrt c$,
\[
 H=(1-c/r^2)h,\qquad D=\sqrt{1-c/r^2}\,D_\infty,\qquad Y=D_\infty .
\]
Here $P(H)=1-c/r^2$ tends to zero even though the scalar is constant. In all three cases $P(H)$ is positive and finite for $r>r_0$ and tends to a finite nonnegative value at $r_0$. Thus the squared norm $-P(H)^{-2}$ of the static Killing field neither vanishes on the exterior nor tends to zero at the first exit. This rules out a regular static Killing horizon there.

(c) For $q\in\partial\cC\setminus\{0\}$ we have $r^2H=q+r^2h\in\intr\cC$ for all $r>0$. Take $z=q$ and $t=r^2$ in the boundary limits. The squared radius of the sphere is $r^2P(H)=P(q+r^2h)\to P(q)$, so its limiting area is $2\pi^2\M(q)$. A limiting area by itself does not imply a regular horizon.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{ent}]
The entropy is the horizon area divided by $4G_5$. By \eqref{M} $\M(q)^{2/3}$ is an infimum of linear functions of $q$, hence superadditive. Equality for $q_1+q_2$ would make $\Phi^{-1}(q_1+q_2)$ a minimizer for $q_1$ and $q_2$ as well. The minimizer for a class in $\intr\cC$ is unique up to scale, as the proof of Theorem~\ref{main} shows, so $q_1$ and $q_2$ would be proportional. The last statement follows from $(x+y)^{3/2}\ge x^{3/2}+y^{3/2}$.
\end{proof}

\section{Examples and limits}

\paragraph{A flop.} Let $X$ be the complete intersection of two hypersurfaces of bidegree $(4,1)$ in $\mathbb P^4_{4,1,1,1,1}\times\mathbb P^1$ \cite[\S7.1]{ahr}. For $D=(x,y)$ one has $D^3=2x^3+12x^2y$ if $y\ge0$ and $D^3=2x^3+12x^2y-64y^3$ if $-x/4\le y\le0$. Here $\cC=\{4q_1\ge q_2\ge0\}$ and
\[
 \M(q)=\tfrac18\sqrt{q_2}\,(6q_1-q_2)\ \ (2q_1\ge q_2),\qquad
 \M(q)=\tfrac18\sqrt{4q_1-q_2}\,(2q_1+q_2)\ \ (2q_1\le q_2).
\]
With $h\propto(1,1)$ and $q=(3,10)$ the flow crosses the flop wall $H_2=2H_1$ once and ends inside the second K\"ahler cone. For the exterior charge $q=(1,-1)$ the same vacuum has $D_\infty\propto(1,1/4)$, so $q\cdot D_\infty>0$. Writing $h=\lambda(1,1)$, the first exit at $1/r^2=\lambda$ has $H_0=\lambda(2,0)$. Then $\M(H_0)=0$ and $\|Y\|\to\infty$. By contrast, the unit-volume vacuum $(1/2,1/4)$ gives $h=(3/2,1)$, so the integral charge $(-3,-2)$ reaches the cone vertex at $r^2=2$ with constant scalar.

\paragraph{A wall with enhanced gauge symmetry.} In the threefold of \cite[App.\ C.2]{ghmmr} with $\kappa_{111}=0$, $\kappa_{112}=3$, $\kappa_{122}=7$, $\kappa_{222}=14$, a divisor $E$ with $q\cdot E=q_2-2q_1$ shrinks to a curve at $t^1=0$. There $\cC=\{q_2\ge2q_1\ge0\}$. For $q=(3,4)$ and $h=\lambda(1,3)$ the first exit occurs at $u_0=\lambda/2$ with
\[
 H_0=\lambda(5/2,5)=\tfrac{5\lambda}{14}\,\Phi(0,1).
\]
The class $(0,1)$ has volume $14$, so this exit has positive $\M$. This example also illustrates the horizon condition in part (c). For the boundary charge $\Phi(0,1)=(7,14)$ the derivative of the chamber polynomial at $(0,1)$ has rows $(6,14)$ and $(14,28)$, with determinant $-28$. Its local analytic inverse gives a metric continuation at the horizon by the same ingoing coordinate formula, although the limiting scalar belongs to the wall. Metric regularity alone would therefore be an insufficient interior criterion. The gauge group is enhanced to $SU(2)$ on the wall. The Weyl reflection $w(q_1,q_2)=(q_2-q_1,q_2)$ fixes $H_0$ and sends $q$ to $(1,4)\in\intr\cC$. If one allows the reflected continuation of \cite{ahr,ghmmr}, its dual coordinates for $u>u_0$ are $w(H)=H_0+(u-u_0)w(q)$ in the interior. This branch reaches a regular horizon and lies beyond the scope of Theorem~\ref{bh}. If $E$ shrinks to a point, the wall carries a strongly coupled theory, and we say nothing about continuation through it.

\paragraph{Other limits.} The solutions are those of the two-derivative theory. We do not discuss rotating or non-spherical solutions with a charge outside $\cC$. We also do not address whether BPS particles exist for each charge in $\cC$, which is the subject of the weak gravity conjectures in \cite{ahr}.

\paragraph{Checks.} The program \texttt{verify\_f12.py} solves $\Phi(D)=q$ for $7{,}000$ charges in these two examples. It tests the closed form of $\M$, the bound from \eqref{M}, superadditivity, and the matching of $\Phi$ and $D\cdot a\cdot b$ on the flop wall. In addition to numerical checks near the first exit, exact rational tests cover all three cases in Theorem~\ref{bh}(b), including a ray on which two defining forms vanish at different positive radii. The program verifies the boundary Jacobian above and follows $1{,}500$ flows in the example of \cite[App.\ C.5]{ghmmr} with $h^{1,1}=3$.

\paragraph{Prior work.} Theorem~\ref{main} is due to Lehmann and Xiao in all dimensions. Their paper contains the function $\M$, the description of the positive-volume boundary used here and the strict inequality for $\M^{2/3}$ \cite[Theorem 3.17]{lx} underlying Corollary~\ref{ent}. The physical picture, including straight flows in dual coordinates and convexity, is due to \cite{ahr}. The present argument connects these results, gives a proof using flops and studies regularity and first exits. A targeted search on 27 December 2026, which included works citing \cite{lx} and \cite{ghmmr}, found no earlier connection. It was not exhaustive.

\paragraph{Provenance.} Claude (Anthropic) developed the original argument and program, wrote the first draft and searched the literature. In an \href{https://github.com/long-mathematics/swampland-conjectures/issues/36}{independent AI review}, ChatGPT (OpenAI) found the counterexample to the original Theorem~\ref{bh}(b) and supplied the ingoing horizon coordinates. This draft combines \href{https://github.com/long-mathematics/swampland-conjectures/pull/42}{Claude's subsequent corrections and numerical checks} with parallel proof revisions and exact tests by ChatGPT. No independent human verification is claimed.

ChatGPT (OpenAI) checked the references and revised the estimates for this version.

\end{document}